\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Correlation bounds for small-weight thresholds of prefix-sum gates, by a smooth window coupling},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\adv}{\mathrm{adv}}
\newcommand{\Sens}{\mathrm{Sens}}
\newcommand{\Pre}{\mathrm{Pre}}
\newcommand{\sgn}{\mathrm{sgn}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\one}{\mathbf{1}}

\title{Correlation bounds for small-weight thresholds of prefix-sum gates, by a smooth window coupling}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $V_t$ be the partial sums of $m$ uniform random signs, $T$ the first time with $|V_T|=a$, and $f$ the parity of $(T-a)/2$ ($f=0$ if $T>m$). For every $a\ge2$, every threshold of a sum of integer functions, each reading at most $r+1$ consecutive partial sums, agrees with $f$ with probability at most $1/2+C(r+2)\ln^3(a+1)\,(n_U/a)^{1/2}$ plus a tail term, where $n_U$ is the bit length of an integer $U\ge1$ that bounds the change of the sum under a swap of two adjacent inputs; the number of summands is unrestricted. At $a=\lceil m^{1/3}\rceil$, for fixed $r$ and $D$, this gives agreement at most $1/2+O((\log m)^{7/2}m^{-1/6})$ for thresholds of $0/1$ such functions with integer weights of total absolute value at most $m^D$. The proof couples inputs with $f=0$ and $f=1$ in overlapping time windows with smoothed membership, which makes the average uncoupled mass at most $\tfrac65\nu e^{-\nu/7}$ for windows of stride $\nu\ge12$, and bounds the advantage of every function by a window factor times its sensitivity to adjacent swaps near the boundary, plus the uncoupled mass and a tail.
\end{abstract}

\section{Introduction}

\paragraph{The function.} Fix integers $m\ge1$ and $a\ge1$. Let $x=(x_1,\dots,x_m)$ be uniform in $\{-1,1\}^m$, and let $V_0=0$ and $V_t=x_1+\dots+x_t$ be its prefix sums, a simple random walk. Let $T=T(x)$ be the least $t\le m$ with $|V_t|=a$, and $T=\infty$ if there is none; when $T$ is finite, $T\equiv a\pmod 2$. The \emph{exit parity} is
\[
f(x)=1\ \text{ if } T\le m \text{ and } (T-a)/2 \text{ is odd},\qquad f(x)=0\ \text{ otherwise}.
\]
For $h\colon\{-1,1\}^m\to\{0,1\}$ put $\adv(h)=\bigl|\Pr[h(x)=f(x)]-\tfrac12\bigr|$. The function $f$ is computed in one pass over the input with a counter for $V_t$. In this note it is a test function for average-case lower bounds under the uniform distribution: we ask which threshold circuits agree with it noticeably more than half of the time. The class studied here is a threshold of gates, each an arbitrary $0/1$ function of one prefix sum (or of $r+1$ consecutive ones), for example majority, exact-count and counting-modulo-$q$ gates on prefixes of the input; for fixed $r$, with integer top weights of total absolute value at most $m^D$ for a fixed $D$, such a circuit agrees with $f$ for $a=\lceil m^{1/3}\rceil$ on a fraction at most $1/2+o(1)$ of the inputs as $m\to\infty$ (Corollary~\ref{cor:circuit}).

For $1\le u\le m-1$ let $x^{(u)}$ be $x$ with the coordinates $u$ and $u+1$ exchanged. If $x_u\ne x_{u+1}$ we say that $x$ has a \emph{site} at $u$; the exchange then changes $V_u$ by $\pm2$ and no other prefix sum.

\begin{theorem}[Thresholds of local sums]\label{thm:local}
There is an absolute constant $C$ such that the following holds for all integers $r\ge0$, $a\ge2$, $m\ge1$, $U\ge1$ and every real $\theta$. Let $A\colon\{-1,1\}^m\to\Z$ be of the form
\[
A(x)=\sum_{t=1}^{m}\Psi_t(V_{t-r},\dots,V_t),\qquad \Psi_t\colon\Z^{r+1}\to\Z \text{ arbitrary}\quad (V_j:=0 \text{ for } j<0),
\]
and suppose that $|A(x^{(u)})-A(x)|\le U$ whenever $x$ has a site at $u$. Then, with $n_U=\lfloor\log_2U\rfloor+1$,
\[
\adv\bigl([A\ge\theta]\bigr)\ \le\ C\,(r+2)\,\ln^3(a+1)\,\Bigl(\frac{n_U}{a}\Bigr)^{1/2}+\tfrac12\Pr[T>m-a/2].
\]
\end{theorem}

Here $U$ bounds the change of $A$ under one adjacent swap; for a weighted sum of $0/1$ gates with integer weights $u_j$ one can take $U=\sum_j|u_j|$.

\begin{corollary}[Circuits over prefix-sum gates]\label{cor:circuit}
Let $r\ge0$, $a\ge2$, $m\ge1$, $U\ge1$ be integers. Let $h=\bigl[\sum_{j=1}^{s}u_jG_j\ge\theta\bigr]$ with an arbitrary number $s$ of gates, integers $u_j$ with $\sum_{j:\,t_j-r\le u\le t_j}|u_j|\le U$ for every $u$ (for example $\sum_j|u_j|\le U$), a real $\theta$, and gates $G_j(x)=\gamma_j(V_{t_j-r},\dots,V_{t_j})$ for arbitrary $\gamma_j\colon\Z^{r+1}\to\{0,1\}$ and times $1\le t_j\le m$ (with $V_j:=0$ for $j<0$). Then $\adv(h)$ satisfies the bound of Theorem~\ref{thm:local}. If moreover $m\ge8$, $a=\lceil m^{1/3}\rceil$ and $U\le m^{D}$ for a real $D\ge0$, then
\[
\Pr[h(x)=f(x)]\ \le\ \frac12+C_D\,(r+2)\,(\ln m)^{7/2}\,m^{-1/6}+2^{-m^{1/3}/9},
\]
where $C_D=C\,((D+1)/\ln 2)^{1/2}$.
\end{corollary}

For $r=0$ a gate is an arbitrary function of one prefix sum, that is, an arbitrary symmetric function of a prefix $x_1,\dots,x_t$ of the input: a majority gate $[V_t\ge c]$, an exact-value gate or a counting gate modulo $q$. For general $r$ a gate sees the value $V_{t-r}$ and the $r$ steps $x_{t-r+1},\dots,x_t$. With $a=\lceil m^{1/3}\rceil$, $U\le m^D$ and $r+1\le m^{\kappa}$ for fixed $D\ge0$ and $\kappa<1/6$, the corollary still gives agreement $1/2+O_D((\ln m)^{7/2}m^{-(1/6-\kappa)})$, since $r+2\le2m^{\kappa}$. The choice $a=\lceil m^{1/3}\rceil$ makes the tail exponentially small in $m^{1/3}$; Theorem~\ref{thm:local} at $a=\lceil(m/\ln m)^{1/2}\rceil$ gives the error $O_D((r+2)(\ln m)^{15/4}m^{-1/4})$ instead, with a tail $O(m^{-(\ln 2)/2})$ that is only polynomially small.

\paragraph{Scope.} Theorem~\ref{thm:local} is an upper bound on the advantage, for every $a\ge2$ and $m\ge1$, with an absolute constant $C$ that is not optimized. The constants in Step~5 of its proof exceed $10^7$; with them the bound is below $1/2$ only for $a>10^{25}$, even for $r=0$ and $n_U=1$, so the content of the theorem is the rate in $a$. The class is a threshold of a sum of functions of $r+1$ consecutive prefix sums: the number of summands is free, but the bound grows with the bit length $n_U$ of the swap changes and is below $1/2$ only when $n_U\le a/(4C^2(r+2)^2\ln^6(a+1))$. This does not give a bound for depth-two majority circuits whose bottom gates are general linear threshold functions, and it does not show that the exponent $1/2$ of $a$ is the right one. Some bound on $U$ is needed: Remark~\ref{rem:exact} computes $f$ exactly with $r=0$ and $U=3^{m-a}$.

\paragraph{Idea of the proof.} A window is a block of $O(\log a)$ consecutive input positions near the exit time. Inputs with $f=0$ and $f=1$ that agree outside one window are paired (coupled), and a coupled pair is joined by a sequence of adjacent swaps. If $h$ separates the pair, $h$ changes at one of these swaps, so the advantage of $h$ is at most a window factor times its swap sensitivity near the boundary $\pm a$ (Theorem~\ref{thm:swap}). The loss of such a coupling is the mass it leaves uncoupled. That mass is an alternating sum over exit times, and with a membership weight that is a $k$-fold binomial smoothing of a window indicator, summation by parts can be applied $k$ times: the uncoupled mass, averaged over the $\nu$ offsets of the windows, is at most $(2k+1)((4k+1)/(2\nu))^k$ for windows of stride $\nu$ (Theorem~\ref{thm:frame}). For a threshold of a local sum, the swap sensitivity is then bounded by the Littlewood--Offord inequality of Erd\H{o}s applied to the swaps after the window, which leave the window and the past of the walk unchanged.

\subsection{The two tools}

The two tools are the frame inequality with its bound on the uncoupled mass (Theorem~\ref{thm:frame}) and the swap-sensitivity bound (Theorem~\ref{thm:swap}); both hold for every Boolean function $h$. Fix integers $\nu\ge6$ and $k$ with $1\le k\le(\nu-2)/4$, and put $N=4\nu$; we assume $a>N$. Let $I$ be the set of the $\nu$ consecutive integers starting at $\lceil3\nu/2\rceil$, and let $b_k$ be the law of twice a Binomial$(k,\frac12)$ variable, $b_k(2i)=2^{-k}\binom ki$ for $0\le i\le k$. The \emph{cutoff} is the convolution
\[
\chi=\one_I*b_k,\qquad \chi(j)=2^{-k}\sum_{i=0}^{k}\binom ki\,\one_I(j-2i).
\]
It takes values in $[0,1]$, it vanishes outside $[\lceil3\nu/2\rceil,3\nu]$ (since $\lceil3\nu/2\rceil+\nu-1+2k\le3\nu$), and $\sum_{i\in\Z}\chi(j-i\nu)=1$ for every integer $j$, because the translates of $I$ by multiples of $\nu$ tile $\Z$.

For an \emph{offset} $o\in\{0,\dots,\nu-1\}$ let $S_o=\{t_0\ge0:\ t_0\equiv o\pmod\nu,\ t_0+N\le m\}$ be the set of window starts; the window of $t_0$ consists of the steps $t_0+1,\dots,t_0+N$. We split the inputs into classes in which everything outside one window is fixed; inside a class we pair inputs with $f=0$ and $f=1$ by a transport plan, and the mass left unpaired is the uncoupled mass. A \emph{class} is a tuple $c=(t_0,\alpha,\ell_1,\beta)$ with $t_0\in S_o$, a word $\alpha\in\{-1,1\}^{t_0}$ all of whose prefix sums lie in $(-a,a)$, an integer $\ell_1$, and a word $\beta\in\{-1,1\}^{m-t_0-N}$. Write $\ell_0$ for the sum of $\alpha$ and $\cB_c$ for the set of window words $w\in\{-1,1\}^N$ with $\ell_0+w_1+\dots+w_N=\ell_1$. For $w\in\cB_c$ let $j(w)$ be the least $j$ with $|\ell_0+w_1+\dots+w_j|=a$ ($j(w)=\infty$ if there is none, and $\chi(\infty):=0$), and put, with $F=(-1)^f$,
\[
\mu_c^{+}(w)=\chi(j(w))\,\one[F(\alpha w\beta)=1],\qquad \mu_c^{-}(w)=\chi(j(w))\,\one[F(\alpha w\beta)=-1].
\]
So the input $\alpha w\beta$ belongs to the window of $t_0$ with weight $\chi(T-t_0)$. Write $|\mu|$ for the total mass of a weight $\mu$. A \emph{plan} for $c$ is a function $\pi_c\colon\cB_c\times\cB_c\to[0,\infty)$ with $\sum_{w'}\pi_c(w,w')\le\mu_c^+(w)$ for every $w$, $\sum_{w}\pi_c(w,w')\le\mu_c^-(w')$ for every $w'$, and total mass $\min(|\mu_c^+|,|\mu_c^-|)$; for example $\pi_c(w,w')=\mu_c^+(w)\mu_c^-(w')/\max(|\mu_c^+|,|\mu_c^-|)$. Fix one plan for every class and put
\[
P_o(h)=2^{-m}\sum_{c}\ \sum_{w,w'\in\cB_c}\pi_c(w,w')\,\one[h(\alpha w\beta)\ne h(\alpha w'\beta)],\qquad U_o=2^{-m}\sum_c\bigl|\,|\mu_c^+|-|\mu_c^-|\,\bigr|,
\]
the sums running over the classes of offset $o$. We call $U_o$ the \emph{uncoupled mass}.

\begin{theorem}[Smooth window frame]\label{thm:frame}
Let $\nu\ge6$, $1\le k\le(\nu-2)/4$, $a>4\nu$ and $m\ge1$ be integers.
\begin{enumerate}[(a)]
\item For every $h\colon\{-1,1\}^m\to\{0,1\}$, every offset $o$ and every choice of plans,
\[
\adv(h)\ \le\ P_o(h)+\tfrac12U_o+\tfrac12\Pr[T>m-3\nu].
\]
\item The average of the uncoupled mass over the $\nu$ offsets satisfies
\[
\frac1\nu\sum_{o=0}^{\nu-1}U_o\ \le\ (2k+1)\Bigl(\frac{4k+1}{2\nu}\Bigr)^{k}.
\]
For $\nu\ge12$ and $k=\lfloor\nu/6\rfloor$ the right-hand side is at most $\tfrac65\,\nu\,(3/8)^{\nu/6}\le\tfrac65\,\nu\,e^{-\nu/7}$.
\end{enumerate}
\end{theorem}

For $x\in\{-1,1\}^m$ and $1\le u\le m-1$ let $\Sens_u(h)$ be the set of inputs $x$ that have a site at $u$ and satisfy $h(x^{(u)})\ne h(x)$, and for $t_0\ge0$ let $\Pre_{t_0}$ be the event that $T>t_0$ and $a-|V_{t_0}|\le3\nu$: the walk has not left $(-a,a)$ by time $t_0$ and is within $3\nu$ of the boundary.

\begin{theorem}[Swap sensitivity]\label{thm:swap}
Let $\nu,k,a,m$ be as in Theorem~\ref{thm:frame}. For every $h\colon\{-1,1\}^m\to\{0,1\}$, every offset $o$ and every integer $t_*\ge0$,
\[
\adv(h)\ \le\ 2(N-1)\!\!\sum_{\substack{t_0\in S_o\\ t_0\ge t_*}}\ \sum_{t_0<u<t_0+N}\!\!\Pr\bigl[\Pre_{t_0}\cap\Sens_u(h)\bigr]\ +\tfrac12U_o+\tfrac12\Pr[T\le t_*+3\nu]+\tfrac12\Pr[T>m-3\nu].
\]
\end{theorem}

For $t_*=0$ the third term vanishes, because $T\ge a>3\nu$. The proof of Theorem~\ref{thm:local} uses Theorem~\ref{thm:swap} with a positive $t_*$; Corollary~\ref{cor:sup} below is not used later.

\begin{corollary}\label{cor:sup}
Let $\nu\ge12$, $a>4\nu$ and $m\ge1$. For $h\colon\{-1,1\}^m\to\{0,1\}$ let $s_\nu(h)$ be the largest value of $\Pr[\Sens_u(h)\mid\Pre_{t_0}]$ over all $0\le t_0\le m-N$ with $\Pr[\Pre_{t_0}]>0$ and all $t_0<u<t_0+N$ ($s_\nu(h)=0$ if there are none). Then
\[
\adv(h)\ \le\ 288\,\nu^3\,s_\nu(h)+\tfrac35\,\nu\,e^{-\nu/7}+\tfrac12\Pr[T>m-3\nu].
\]
In particular every symmetric function $h$ has $\adv(h)\le\tfrac35\nu e^{-\nu/7}+\tfrac12\Pr[T>m-3\nu]$.
\end{corollary}

\paragraph{Credit and priority.} The small-ball bound is the theorem of Erd\H{o}s on a lemma of Littlewood and Offord \cite[Theorem~1]{Erd45}, proved there from Sperner's theorem. Joining pairs by paths of local moves and bounding the load of every move is the method of canonical paths for Markov chains, see Sinclair \cite[Section~1]{Sin92}. The reflection principle and repeated summation by parts of an alternating sum are classical. For polynomial-size threshold circuits with polynomial weights, Hajnal, Maass, Pudl\'ak, Szegedy and Tur\'an separated depth two from depth three \cite{HMPST93}. Within the present gate model, $f$ has depth three: $f=\bigvee_t\bigl([|V_t|=a]\wedge\bigwedge_{s<t}[|V_s|<a]\bigr)$ over the $t\le m$ with $(t-a)/2$ odd, an OR of ANDs of gates with $r=0$, while by Corollary~\ref{cor:circuit} a single threshold over such gates with integer weights of total absolute value at most $m^D$, $D$ fixed, agrees with $f$ for $a=\lceil m^{1/3}\rceil$ on a fraction at most $1/2+o(1)$ of the inputs. To our knowledge, the coupling with smoothed window membership (Theorem~\ref{thm:frame}), the swap-sensitivity bound (Theorem~\ref{thm:swap}) and Theorem~\ref{thm:local} have not been stated before.

\section{The simple walk and the frame inequality}\label{sec:frame}

Throughout, $S_0=0,S_1,S_2,\dots$ is a simple random walk, $p_n(z)=\Pr[S_n=z]$, and for $d\ge1$, $j\ge1$, $\eta(j,d)$ is the probability that the first $i$ with $S_i=d$ is $i=j$; put $\eta(j,d)=0$ for $j\le0$. We extend $x$ to an infinite sequence of independent uniform signs; then $V_t$ is defined for every $t\ge0$, and we write $T_\infty$ for the least $t\ge0$ with $|V_t|=a$, so that $T=T_\infty$ when $T_\infty\le m$. We use that $p_n$ is symmetric and unimodal on its lattice $z\equiv n\pmod2$, with
\begin{equation}\label{eq:max}
\max_zp_n(z)=\binom{n}{\lfloor n/2\rfloor}2^{-n}\le(n+1)^{-1/2}\qquad(n\ge0).
\end{equation}
(For $n=2i$ the numbers $c_i=\binom{2i}{i}4^{-i}$ satisfy $c_{i+1}^2(2i+3)/(c_i^2(2i+1))=(2i+1)(2i+3)/(2i+2)^2<1$ and $c_0=1$; for $n=2i+1$ the maximum is $c_{i+1}\le(2i+3)^{-1/2}$.)

\begin{lemma}[Simple walk]\label{lem:walk}
\begin{enumerate}[(i)]
\item For $d\ge1$ and $j\ge1$: $\eta(j,d)=\tfrac12\bigl(p_{j-1}(d-1)-p_{j-1}(d+1)\bigr)$.
\item For $n\ge0$: $\Pr[T_\infty>n]\le2^{-\lfloor n/(2a^2)\rfloor}$.
\item For $n\ge1$: $\Pr[T_\infty\le n]\le4e^{-a^2/(2n)}$.
\item For every integer $v$ with $|v|<a$: $\sum_{t\ge0}\Pr[T_\infty>t,\ V_t=v]=a-|v|$.
\item For integers $n\ge1$ and $0\le y<a$: $\Pr[\max_{i\le n}S_i<a,\ S_n=y]\le\dfrac{2a(a-y)}{n}\,p_n(y)$.
\end{enumerate}
\end{lemma}

The proofs are standard and are given in Appendix~\ref{app:walk}.

\begin{proof}[Proof of Theorem~\ref{thm:frame}(a)]
Let $H=(-1)^h$, so that $\adv(h)=\frac12|\E[FH]|$. For an input $x$ put $\omega(x)=\sum_{t_0\in S_o}\chi(T(x)-t_0)\in[0,1]$, with $\omega(x)=0$ if $T=\infty$. If $\chi(T-t_0)>0$ then $\nu\le T-t_0\le3\nu$. So for $t_0\in S_o$ with $\chi(T-t_0)>0$ the prefix $\alpha=(x_1,\dots,x_{t_0})$ stays inside $(-a,a)$, the exit happens at step $j=T-t_0\le3\nu$ of the window, and $x=\alpha w\beta$ for exactly one class $c=(t_0,\alpha,\ell_1,\beta)$ and $w\in\cB_c$, with $j(w)=T-t_0$. Conversely every class $c$ and $w\in\cB_c$ with $\chi(j(w))>0$ arise in this way from $x=\alpha w\beta$. In other words, $x$ is counted in the window of each $t_0\in S_o$ with weight $\chi(T-t_0)$, and these weights add up to $\omega(x)$. Hence
\begin{equation}\label{eq:classsum}
2^{-m}\sum_c\sum_{w\in\cB_c}\bigl(\mu_c^+(w)-\mu_c^-(w)\bigr)H(\alpha w\beta)=\E[\omega FH].
\end{equation}
If $T\le m-3\nu$, every $t_0\equiv o\pmod\nu$ with $\chi(T-t_0)>0$ has $t_0\ge T-3\nu>0$ (as $T\ge a>4\nu$) and $t_0+N\le T-\nu+N\le m$, so $t_0\in S_o$ and $\omega(x)=1$. Therefore $|\E[FH]-\E[\omega FH]|\le\Pr[\omega<1]\le\Pr[T>m-3\nu]$.

Fix a class and drop the index $c$. Then
\begin{align*}
\sum_w(\mu^+-\mu^-)(w)H(w)&=\sum_{w,w'}\pi(w,w')\bigl(H(w)-H(w')\bigr)\\
&\quad+\sum_w\Bigl(\mu^+(w)-\sum_{w'}\pi(w,w')\Bigr)H(w)-\sum_{w'}\Bigl(\mu^-(w')-\sum_w\pi(w,w')\Bigr)H(w'),
\end{align*}
where $H(w)$ stands for $H(\alpha w\beta)$. The coefficients in the last two sums are nonnegative with total masses $|\mu^+|-|\pi|$ and $|\mu^-|-|\pi|$, whose sum is $\bigl||\mu^+|-|\mu^-|\bigr|$ because $|\pi|=\min(|\mu^+|,|\mu^-|)$. Also $|H(w)-H(w')|=2\cdot\one[h(\alpha w\beta)\ne h(\alpha w'\beta)]$. Summing over the classes with weight $2^{-m}$ and using \eqref{eq:classsum} gives $|\E[\omega FH]|\le2P_o(h)+U_o$, hence $|\E[FH]|\le2P_o(h)+U_o+\Pr[T>m-3\nu]$.
\end{proof}

\section{The uncoupled mass}\label{sec:mass}

For a function $g$ of an integer variable write $\Delta g(j)=g(j+2)-g(j)$; for functions of two variables the subscript names the variable. Let $D=\delta_{1}-\delta_{-1}$, so that $(D*g)(z)=g(z-1)-g(z+1)$ for a function $g$ on $\Z$, and write $\|g\|_1=\sum_z|g(z)|$.

\begin{lemma}[Differences in time, in $\ell^1$]\label{lem:ell1}
For all integers $l\ge0$ and $j\ge2$,
\begin{equation}\tag{B}\label{eq:B}
\sum_{d\ge1}d\,\bigl|\Delta_j^{l}\eta(j,d)\bigr|\ \le\ \frac{2l+1}{2}\Bigl(\frac{2l+1}{j-1}\Bigr)^{l},
\end{equation}
and for all integers $r\ge0$ and $n\ge1$, with $0^0=1$,
\begin{equation}\tag{C}\label{eq:C}
\sum_{z\in\Z}\bigl|\Delta_n^{r}p_n(z)\bigr|\ \le\ \Bigl(\frac{2r}{n}\Bigr)^{r}.
\end{equation}
\end{lemma}

The proof is in Appendix~\ref{app:walk}; it splits $p_n$ into convolution factors and lets each factor absorb one difference.

\begin{proof}[Proof of Theorem~\ref{thm:frame}(b)]
\emph{Step 1: a formula for $U_o$.} For $1\le d\le3\nu$ and $z\in\Z$ put
\[
w_d(z)=\sum_{j\equiv d\ (2)}(-1)^{(j-d)/2}\,\chi(j)\,\eta(j,d)\,p_{N-j}(z),\qquad W_d=\sum_{z\in\Z}|w_d(z)|.
\]
Let $c=(t_0,\alpha,\ell_1,\beta)$ be a class and $d=a-|\ell_0|$. If $d>3\nu$ then $j(w)\ge d>3\nu$ and $\mu_c^\pm=0$. Let $d\le3\nu$; then $\ell_0\ne0$. Within $3\nu$ steps a walk started at $\ell_0$ cannot reach the boundary point $-\sgn(\ell_0)a$, which is at distance $2a-d>3\nu$. So for $j\le3\nu$ the number of words $w\in\cB_c$ with $j(w)=j$ is $2^N \eta(j,d)\,p_{N-j}(\ell_1-\sgn(\ell_0)a)$: the walk makes its first passage to distance $d$ in the direction of $\ell_0$ at step $j$, reaching $\sgn(\ell_0)a$, and its remaining $N-j$ steps take it from there to $\ell_1$. For such $w$, $T=t_0+j$ and $F(\alpha w\beta)=(-1)^{(t_0+j-a)/2}$, and $\eta(j,d)=0$ unless $j\equiv d\pmod2$, in which case $(t_0+j-a)/2=(t_0+d-a)/2+(j-d)/2$ with $(t_0+d-a)/2$ an integer. Therefore $\bigl||\mu_c^+|-|\mu_c^-|\bigr|=2^N\bigl|w_d(\ell_1-\sgn(\ell_0)a)\bigr|$. The number of prefixes $\alpha$ with sum $\ell_0$ is $2^{t_0}q_{t_0}(\ell_0)$, where $q_t(v)=\Pr[T_\infty>t,\ V_t=v]$, and there are $2^{m-t_0-N}$ words $\beta$. Summing over $\ell_1$,
\[
U_o=\sum_{t_0\in S_o}\ \sum_{\ell_0:\ a-|\ell_0|\le3\nu}q_{t_0}(\ell_0)\,W_{a-|\ell_0|}.
\]
Every $t_0\ge0$ lies in $S_o$ for at most one offset $o$, so summing over $o$ replaces $\sum_{t_0\in S_o}q_{t_0}(\ell_0)$ by at most $\sum_{t_0\ge0}q_{t_0}(\ell_0)=a-|\ell_0|$ (Lemma~\ref{lem:walk}(iv)); and two levels $\ell_0$ have $a-|\ell_0|=d$. Hence
\begin{equation}\label{eq:avg}
\frac1\nu\sum_{o=0}^{\nu-1}U_o\ \le\ \frac1\nu\sum_{\ell_0:\ a-|\ell_0|\le3\nu}(a-|\ell_0|)\,W_{a-|\ell_0|}=\frac2\nu\sum_{d=1}^{3\nu}d\,W_d.
\end{equation}

\emph{Step 2: summation by parts.} Fix $d$ and $z$ and put $\varphi(j)=\eta(j,d)\,p_{N-j}(z)$ for $j\le N$. Inserting the definition of $\chi$ and substituting $j=j'+2i$,
\[
w_d(z)=2^{-k}\!\!\sum_{\substack{j'\in I\\ j'\equiv d\ (2)}}\!\!(-1)^{(j'-d)/2}\sum_{i=0}^{k}\binom ki(-1)^i\varphi(j'+2i)=(-2)^{-k}\!\!\sum_{\substack{j'\in I\\ j'\equiv d\ (2)}}\!\!(-1)^{(j'-d)/2}\,\Delta^k\varphi(j').
\]
The weights $(-1)^i\binom ki$ are, up to the sign $(-1)^k$, the coefficients of the $k$-th difference, so the $k$ differences fall on $\varphi$ with no boundary terms. All arguments satisfy $j'+2i\le\lceil3\nu/2\rceil+\nu-1+2k\le3\nu<N$. By the product rule for differences, $\Delta^k(vw)(j)=\sum_{l+r=k}\binom kl\Delta^lv(j)\,\Delta^rw(j+2l)$, applied to $v(j)=\eta(j,d)$ and $w(j)=p_{N-j}(z)$,
\[
|w_d(z)|\le2^{-k}\sum_{\substack{j'\in I\\ j'\equiv d\ (2)}}\ \sum_{l+r=k}\binom kl\,\bigl|\Delta_j^l\eta(j',d)\bigr|\cdot\bigl|(\Delta_n^rp_n)(z)\bigr|_{n=N-j'-2k},
\]
because $\Delta^rw(j'+2l)=(-1)^r(\Delta_n^rp_n)(z)$ at $n=N-j'-2l-2r$ (the index $n=N-j$ decreases by $2$ when $j$ increases by $2$, which gives the sign $(-1)^r$).

\emph{Step 3: the $\ell^1$ bounds.} Multiply by $d$ and sum over $z$ and over $d\ge1$. Since $\eta(j'+2i,d)=0$ unless $d\equiv j'\pmod2$, the condition $j'\equiv d$ may be dropped, and \eqref{eq:B} and \eqref{eq:C} apply for each $j'\in I$: there $j'-1\ge\lceil3\nu/2\rceil-1\ge\nu$ and $n=N-j'-2k\ge4\nu-\lceil3\nu/2\rceil-\nu+1-2k\ge\nu$, the last step by $2k\le\nu/2-1$. For $l+r=k$ this gives
\[
\frac{2l+1}{2}\Bigl(\frac{2l+1}{j'-1}\Bigr)^{l}\Bigl(\frac{2r}{n}\Bigr)^{r}\le\Bigl(k+\frac12\Bigr)\Bigl(\frac{2k+1}{\nu}\Bigr)^{l}\Bigl(\frac{2k}{\nu}\Bigr)^{r}.
\]
The set $I$ has $\nu$ elements and $\sum_{l+r=k}\binom kl(2k+1)^l(2k)^r=(4k+1)^k$ by the binomial theorem, so
\[
\sum_{d=1}^{3\nu}d\,W_d\ \le\ 2^{-k}\,\nu\,\Bigl(k+\frac12\Bigr)\Bigl(\frac{4k+1}{\nu}\Bigr)^{k},
\]
and \eqref{eq:avg} gives the first claim of (b).

\emph{Step 4: the choice $k=\lfloor\nu/6\rfloor$.} Let $\nu\ge12$. Then $1\le k\le\nu/6\le(\nu-2)/4$, $2k+1\le\nu/3+1\le\nu/2$, $(4k+1)/(2\nu)\le\frac13+\frac1{2\nu}\le\frac38$ and $k\ge\nu/6-\frac56$. So the bound is at most $\frac\nu2(8/3)^{5/6}(3/8)^{\nu/6}$, and $(8/3)^{5/6}<2.27<\frac{12}5$, $(3/8)^{1/6}<e^{-1/7}$.
\end{proof}

\section{Routing and swap sensitivity}\label{sec:route}

A permutation $\sigma$ of the positions $1,\dots,N$ acts on words by $(\sigma y)_{\sigma(p)}=y_p$. Every $\sigma$ is a product $\tau_J\cdots\tau_1$ of adjacent transpositions in which every adjacent transposition $(p\ \,p+1)$ occurs at most $N-1$ times (bubble sort needs at most $N-1$ passes, and a pass uses each adjacent transposition at most once); fix such a product for every $\sigma$. Let $\cB$ be the set of words in $\{-1,1\}^N$ with a given sum. For $x,x'\in\cB$ a \emph{route} from $x$ to $x'$ is the following random sequence of words. Draw $z$ uniformly from $\cB$, then $\sigma$ uniformly from the permutations with $\sigma x=z$ and $\sigma'$ uniformly from those with $\sigma'x'=z$, with products $\tau_J\cdots\tau_1$ and $\tau'_{J'}\cdots\tau'_1$. The route applies $\tau_1,\dots,\tau_J$ to $x$ in this order, reaching $z$, and then $\tau'_{J'},\dots,\tau'_1$ in this order, reaching $x'$. Each application of a transposition is a \emph{move}; its \emph{position} is $p$ if the transposition is $(p\ \,p+1)$, and its \emph{preceding word} is the word it is applied to.

\begin{lemma}[Routing with a load bound]\label{lem:route}
Let $\pi\colon\cB\times\cB\to[0,\infty)$ have all row sums and all column sums at most $1$. For a position $1\le p\le N-1$ and a set $E\subseteq\cB$ let $L_{p,E}(x,x')$ be the number of moves of the route from $x$ to $x'$ that have position $p$ and preceding word in $E$. Then
\[
\E\Bigl[\sum_{x,x'\in\cB}\pi(x,x')\,L_{p,E}(x,x')\Bigr]\le2(N-1)\,|E|.
\]
\end{lemma}

\begin{proof}
For a fixed $x$ the sets $\{\sigma:\sigma x=z\}$, $z\in\cB$, are the cosets of the stabilizer of $x$ and have equal size, so $\sigma$ is uniform on all permutations, whatever $x'$ is; for the same reason $\sigma'$ is uniform on all permutations. The moves of the first half depend on $(x,\sigma)$ only, and the preceding word of the $i$-th move is $\tau_{i-1}\cdots\tau_1x$, which for fixed $\sigma$ and $i$ is a bijection of $\cB$ in $x$. As the row sums of $\pi$ are at most $1$, the first half contributes at most $\E_\sigma\bigl[\#\{i:\tau_i=(p\ \,p+1)\}\bigr]\cdot|E|\le(N-1)|E|$. In the second half the move that applies $\tau'_i$ has preceding word $\tau'_i\cdots\tau'_1x'$, a bijection of $\cB$ in $x'$, and the column sums of $\pi$ are at most $1$; this half also contributes at most $(N-1)|E|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:swap}]
By Theorem~\ref{thm:frame}(a) it suffices to bound $P_o(h)$. The classes with $t_0<t_*$ contribute to $P_o(h)$ at most $2^{-m}\sum_{c:\,t_0<t_*}|\pi_c|\le\frac12\,2^{-m}\sum_{c:\,t_0<t_*}(|\mu_c^+|+|\mu_c^-|)=\frac12\E\bigl[\sum_{t_0\in S_o,\,t_0<t_*}\chi(T-t_0)\bigr]\le\frac12\Pr[T\le t_*+3\nu]$, since $\chi(T-t_0)>0$ forces $T\le t_0+3\nu$ and the weights of one input sum to at most $1$.

Fix a class $c=(t_0,\alpha,\ell_1,\beta)$ with $t_0\ge t_*$ and $\pi_c\ne0$; then $a-|\ell_0|\le3\nu$, because $j(w)\ge a-|\ell_0|$. The row and column sums of $\pi_c$ are at most $\max\chi\le1$. For $1\le p\le N-1$ let $E_p$ be the set of $y\in\cB_c$ with $\alpha y\beta\in\Sens_{t_0+p}(h)$. If $h(\alpha w\beta)\ne h(\alpha w'\beta)$, then along every route from $w$ to $w'$ the value of $h(\alpha\,\cdot\,\beta)$ changes at some move; if its position is $p$ and its preceding word is $y$, then $y_p\ne y_{p+1}$ (the move changes the word) and $h$ changes when the steps $t_0+p$ and $t_0+p+1$ of $\alpha y\beta$ are exchanged, so $y\in E_p$. By Lemma~\ref{lem:route},
\[
\sum_{w,w'}\pi_c(w,w')\,\one[h(\alpha w\beta)\ne h(\alpha w'\beta)]\le2(N-1)\sum_{p=1}^{N-1}|E_p|.
\]
For a fixed $t_0$ the map $(c,y)\mapsto\alpha y\beta$ is injective, and its image over the classes above lies in $\Pre_{t_0}$. So $2^{-m}$ times the sum of $|E_p|$ over these classes is at most $\Pr[\Pre_{t_0}\cap\Sens_{t_0+p}(h)]$. Summing over $t_0\in S_o$ with $t_0\ge t_*$ gives the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sup}]
Take $k=\lfloor\nu/6\rfloor$ and $t_*=0$ in Theorem~\ref{thm:swap} and average over the offsets. Every $t_0\ge0$ lies in at most one $S_o$, and by Lemma~\ref{lem:walk}(iv), $\sum_{t_0\ge0}\Pr[\Pre_{t_0}]=2\sum_{d=1}^{3\nu}d=3\nu(3\nu+1)$. So the average of the first term is at most $2(N-1)^2\,s_\nu(h)\cdot3\nu(3\nu+1)/\nu=2(4\nu-1)^2(9\nu+3)\,s_\nu(h)\le288\nu^3s_\nu(h)$, and the average of $\frac12U_o$ is at most $\frac35\nu e^{-\nu/7}$ by Theorem~\ref{thm:frame}(b). A symmetric function has $\Sens_u(h)=\emptyset$ for every $u$.
\end{proof}

\section{Thresholds of local sums}\label{sec:local}

\begin{lemma}[{Erd\H{o}s \cite[Theorem~1]{Erd45}, in the form used}]\label{lem:lo}
Let $\xi_1,\dots,\xi_M$ be independent and uniform on $\{0,1\}$, let $c_0,d_1,\dots,d_M$ be real and $\tau>0$, and suppose that $M'$ of the $d_i$ have $|d_i|\ge\tau$. Then for every real $y$,
\[
\Pr\Bigl[c_0+\sum_i\xi_id_i\in[y,y+\tau)\Bigr]\le\binom{M'}{\lfloor M'/2\rfloor}2^{-M'}\le(M'+1)^{-1/2}.
\]
\end{lemma}

\begin{proof}
Condition on the $\xi_i$ with $|d_i|<\tau$; replace $\xi_i$ by $1-\xi_i$ where $d_i<0$. Both operations only change $c_0$, so let all $M'$ remaining $d_i$ be at least $\tau$. If $S\subsetneq S'$ are sets of indices, the sums over $S'$ and $S$ differ by at least $\tau$, so the sets $S$ whose sum lies in a half-open interval of length $\tau$ form an antichain, which has at most $\binom{M'}{\lfloor M'/2\rfloor}$ members by Sperner's theorem. The last inequality is \eqref{eq:max}.
\end{proof}

Let $A$ be as in Theorem~\ref{thm:local} and $R=r+2$. For an input $x$ with a site at $u$ put $\Gamma_u(x)=A(x^{(u)})-A(x)$. The exchange replaces $V_u$ by $2V_{u-1}-V_u$ and changes no other prefix sum, and only the summands $\Psi_t$ with $u\le t\le u+r$ read $V_u$; so $|\Gamma_u(x)|$ is a function of the prefix sums $V_j$ with $u-\max(r,1)\le j\le u+r$, $j\ne u$ (the pair $\{V_u,2V_{u-1}-V_u\}=\{V_{u-1}\pm1\}$ is fixed by $V_{u-1}$). It is an integer in $[0,U]$; if $\Gamma_u(x)\ne0$ its \emph{scale} is $\mathrm{sc}_u(x)=\lfloor\log_2|\Gamma_u(x)|\rfloor\in\{0,\dots,n_U-1\}$. For a site $u$ with $\Gamma_u\ne0$ its \emph{rank} $\rho_u(x)$ is the number of sites $i>u$ with $i\equiv u\pmod R$, $\Gamma_i(x)\ne0$ and $\mathrm{sc}_i(x)\ge\mathrm{sc}_u(x)$. For example, if $u_1<\dots<u_q$ are the sites in one residue class with $\Gamma\ne0$ and one common scale, then $\rho_{u_i}\ge q-i$.

\begin{lemma}[Sites of low rank]\label{lem:rank}
For every input $x$ and every integer $K\ge0$, the number of sites $u$ of $x$ with $\Gamma_u(x)\ne0$ and $\rho_u(x)<K$ is at most $R\,n_U\,K$.
\end{lemma}

\begin{proof}
Fix a residue class modulo $R$ and a scale $\mathrm{sc}$, and let $u_1<\dots<u_q$ be the sites in this class with $\Gamma\ne0$ and scale exactly $\mathrm{sc}$. Then $\rho_{u_i}\ge q-i$, so $\rho_{u_i}<K$ holds for at most $K$ indices $i$. There are $R$ classes and $n_U$ scales.
\end{proof}

\begin{lemma}[A summation]\label{lem:abel}
Let $\cQ$ be a finite measure of total mass at most $Q$ on a set carrying a function $M$ with values in the nonnegative integers, and let $B>0$ and an integer $D_0\ge1$ be such that $\cQ(M<x)\le B(x+D_0)$ for every integer $x\ge0$. Then
\[
\int\min\bigl(1,\,4(M+1)^{-1/2}\bigr)\,d\cQ\ \le\ 2BD_0+28\sqrt{BQ}.
\]
\end{lemma}

The proof, an Abel summation, is in Appendix~\ref{app:abel}.

\begin{proof}[Proof of Theorem~\ref{thm:local}]
\emph{Plan.} By Theorem~\ref{thm:swap} it suffices to bound, for each swap position $u$ inside a window, the probability that the threshold changes under the swap at $u$. Conditioned on everything except the swaps at positions congruent to $u$ modulo $r+2$ after the window, $A$ is a constant plus a sum of independent bits times coefficients, and the threshold changes at $u$ only if this sum falls in an interval of length $2|A(x^{(u)})-A(x)|$; Lemma~\ref{lem:lo} makes this unlikely once many later sites have coefficients of the same or a larger scale (Step~2). Lemma~\ref{lem:rank} shows that few sites lack such later sites, and Lemma~\ref{lem:abel} sums the bounds.

Put $\Theta=R\,\ln^3(a+1)\,(n_U/a)^{1/2}$ and $h=[A\ge\theta]$. Let $a_0$ be an absolute constant, fixed by the requirements (P1)--(P3) below. If $a<a_0$ then $\Theta\ge2\ln^3(3)\,a_0^{-1/2}$ and the theorem holds once $C\ge\sqrt{a_0}$; if $\Theta\ge1$ it holds once $C\ge\frac12$. So let $a\ge a_0$ and $\Theta<1$; then $R^2n_U\ln^6(a+1)<a$, in particular $r<\sqrt a$. Put
\[
\nu=\lceil7\ln a\rceil,\quad k=\lfloor\nu/6\rfloor,\quad N=4\nu,\quad t_*=\lfloor a^2/(4\ln a)\rfloor,\quad D_0=\lceil(N+r)/R\rceil.
\]
For $a\ge a_0$ and $r<\sqrt a$ the following hold: (P1) $\nu\ge12$, $N\le32\ln a$ and $N+r<a/2$; (P2) $t_*\ge2r+1$ and $a/(t_*-r)\le9\ln a/a$; (P3) $t_*+3\nu\le a^2/(3\ln a)$. (With $r<\sqrt a$, in each inequality the larger side grows faster in $a$ than the smaller side, for example $a^2/(4\ln a)-r-1\ge a^2/(9\ln a)$ in (P2), so each holds for all sufficiently large $a$.) Also $1\le D_0\le N/2+2\le N$.

\emph{Step 1: reduction.} Average Theorem~\ref{thm:swap} over the offsets, with this $t_*$. By Theorem~\ref{thm:frame}(b) the average of $\frac12U_o$ is at most $\frac35\nu e^{-\nu/7}\le\frac35\nu/a$; by Lemma~\ref{lem:walk}(iii) with $n=t_*+3\nu\le a^2/(3\ln a)$ (P3), $\Pr[T\le t_*+3\nu]\le4e^{-(3/2)\ln a}=4a^{-3/2}$; and $3\nu\le a/2$. So, writing $\Sigma_o=\sum_{t_0\in S_o,\,t_0\ge t_*}\sum_{t_0<u<t_0+N}\Pr[\Pre_{t_0}\cap\Sens_u(h)]$,
\begin{equation}\label{eq:red}
\adv(h)\le\frac{2(N-1)}{\nu}\sum_{o=0}^{\nu-1}\Sigma_o+\frac{3\nu}{5a}+2a^{-3/2}+\tfrac12\Pr[T>m-a/2].
\end{equation}

\emph{Step 2: the swap event is a small-ball event.} Let $x\in\Sens_u(h)$. Then $\Gamma_u(x)\ne0$, and $\theta$ lies between $A(x)$ and $A(x)+\Gamma_u(x)$ in the sense that $A(x)\in[\theta-|\Gamma_u|,\theta+|\Gamma_u|)$. This interval is covered by the four half-open intervals of length $2^{\mathrm{sc}_u}$ that start at $\theta+(i-2)2^{\mathrm{sc}_u}$, $i=0,1,2,3$.

\emph{Step 3: swaps after the window.} Fix $t_0\in S_o$ with $t_0\ge t_*$, put $t_1=t_0+N$, and fix $t_0<u<t_1$. Let $\mathcal J$ be the set of times $i$ with $t_1+r+1\le i\le m-1$ and $i\equiv u\pmod R$. Two different members of $\mathcal J$ differ by at least $R\ge2$. Hence an exchange at a site $i\in\mathcal J$ changes $V_i$ only and leaves the set of sites in $\mathcal J$ unchanged (the site condition at $i'$ reads the steps $i'$ and $i'+1$, and $\{i',i'+1\}$ is disjoint from $\{i,i+1\}$ for $i'\ne i$). So the exchanges at the sites in $\mathcal J$ partition $\{-1,1\}^m$ into orbits; on an orbit with $M_0$ such sites the $2^{M_0}$ inputs are equally likely and are indexed by independent uniform bits $\xi_i=\one[V_i=V_{i-1}+1]$. Every summand $\Psi_t$ reads $r+1<R$ consecutive prefix sums, at most one of which has its time in $\mathcal J$. Therefore, on an orbit, $A=c_0+\sum_i\xi_id_i$, where $d_i$ is the difference of $\sum_{t=i}^{\min(i+r,m)}\Psi_t$ between $V_i=V_{i-1}+1$ and $V_i=V_{i-1}-1$; the numbers $c_0$ and $d_i$ depend only on prefix sums that no exchange changes, so they are constant on the orbit, and $|d_i|=|\Gamma_i|$. All prefix sums up to time $t_1+r$ are constant on the orbit, hence so are the event $\Pre_{t_0}$, the site at $u$, $|\Gamma_u|$ (which reads times up to $u+r\le t_1+r-1$), the four intervals of Step~2, and
\[
M_{t_0,u}:=\#\{i\in\mathcal J:\ i \text{ is a site},\ |\Gamma_i|\ge2^{\mathrm{sc}_u}\}.
\]
Lemma~\ref{lem:lo} with $\tau=2^{\mathrm{sc}_u}$, applied to each of the four intervals on each orbit, gives
\begin{equation}\label{eq:orbit}
\Pr[\Pre_{t_0}\cap\Sens_u(h)]\le\E\Bigl[\one[\Pre_{t_0},\ \text{site at }u,\ \Gamma_u\ne0]\cdot\min\bigl(1,4(M_{t_0,u}+1)^{-1/2}\bigr)\Bigr].
\end{equation}

\emph{Step 4: few sites have few later swaps.} The sites counted by the rank $\rho_u$ but not by $M_{t_0,u}$ lie in $(u,t_1+r]$ and are congruent to $u$ modulo $R$, so there are at most $D_0$ of them: $M_{t_0,u}\ge\rho_u-D_0$. For an integer $K\ge0$ let $E_{u,K}$ be the event that $u$ is a site, $\Gamma_u\ne0$ and $\rho_u<K$. It is determined by the prefix sums at times at least $u-\max(r,1)\ge t_0-r$, that is, by $V_{t_0-r}$ and the steps after time $n:=t_0-r$; here $n\ge1$ by (P2). On $\Pre_{t_0}$ the walk stays in $(-a,a)$ up to time $n$ and $0<a-|V_n|\le3\nu+r\le N+r$. By the Markov property at time $n$ and Lemma~\ref{lem:walk}(v), applied to the walk or its mirror image with $y=|V_n|$,
\begin{align*}
\Pr[\Pre_{t_0}\cap E_{u,K}]&\le\sum_{v:\ 0<a-|v|\le N+r}\Pr\bigl[\max_{i\le n}\sgn(v)V_i<a,\ V_n=v\bigr]\cdot\Pr[E_{u,K}\mid V_n=v]\\
&\le\frac{2a(N+r)}{t_0-r}\,\Pr[E_{u,K}].
\end{align*}
Every time $u$ lies in $(t_0,t_0+N)$ for at most four $t_0\in S_o$, since the members of $S_o$ are $\nu$ apart and $N=4\nu$. Let $\cQ_o$ be the measure that gives a triple $(t_0,u,x)$, with $t_0\in S_o$, $t_0\ge t_*$, $t_0<u<t_0+N$ and $x\in\Pre_{t_0}$ with a site at $u$ and $\Gamma_u(x)\ne0$, the mass $2^{-m}$, and let $M=M_{t_0,u}(x)$ on it. For every integer $x\ge0$, by $M\ge\rho_u-D_0$ and Lemma~\ref{lem:rank},
\[
\cQ_o(M<x)\le\sum_{t_0}\sum_u\Pr[\Pre_{t_0}\cap E_{u,x+D_0}]\le\frac{2a(N+r)}{t_*-r}\cdot4\,\E\bigl[\#\{u:E_{u,x+D_0}\}\bigr]\le B(x+D_0),
\]
with $B=8a(N+r)R\,n_U/(t_*-r)$. The total mass of $\cQ_o$ is at most $Q_o:=(N-1)\sum_{t_0\in S_o}\Pr[\Pre_{t_0}]$.

\emph{Step 5: assembly.} By \eqref{eq:orbit} and Lemma~\ref{lem:abel}, $\Sigma_o\le2BD_0+28\sqrt{BQ_o}$. As in the proof of Corollary~\ref{cor:sup}, the average of $Q_o$ over the offsets is at most $(N-1)(9\nu+3)\le4N^2$, so the average of $\sqrt{Q_o}$ is at most $2N$ by the Cauchy--Schwarz inequality. With \eqref{eq:red},
\[
\adv(h)\le2N\bigl(2BD_0+56N\sqrt B\bigr)+\frac{3\nu}{5a}+2a^{-3/2}+\tfrac12\Pr[T>m-a/2].
\]
By (P2) and $N+r\le NR$, $B\le72NR^2n_U\ln a/a$. So with (P1), $N^2\sqrt B\le9N^{5/2}R(n_U\ln a/a)^{1/2}\le9\cdot32^{5/2}\,\Theta$, and $NBD_0\le N^2B\le72\cdot32^3\,\Theta^2\le72\cdot32^3\,\Theta$ since $\Theta<1$. Finally $\nu/a$ and $a^{-3/2}$ are at most $8\ln a/a\le8\,\Theta$. This proves the theorem with an absolute constant $C$; only the fact that these constants are absolute is used.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:circuit}]
Put $\Psi_t=\sum_{j:\,t_j=t}u_j\gamma_j$. Then $\sum_ju_jG_j=\sum_t\Psi_t(V_{t-r},\dots,V_t)$ is integer valued, and an exchange at a site $u$ changes only $V_u$, hence only the gates with $t_j-r\le u\le t_j$, each by at most $1$; so the sum changes by at most $U$. So Theorem~\ref{thm:local} applies. Let $m\ge8$, $a=\lceil m^{1/3}\rceil$ and $U\le m^D$. Then $n_U\le1+D\log_2m\le(D+1)\ln m/\ln2$, $\ln(a+1)\le\ln m$ and $a\ge m^{1/3}$, which gives the first error term. For the tail, $a\le m$ gives $m-a/2\ge m/2$, and $2a^2\le2(m^{1/3}+1)^2\le\frac92m^{2/3}$ for $m\ge8$; so $\lfloor(m-a/2)/(2a^2)\rfloor\ge m^{1/3}/9-1$ and, by Lemma~\ref{lem:walk}(ii), $\frac12\Pr[T>m-a/2]\le2^{-m^{1/3}/9}$.
\end{proof}

\begin{remark}[Exponential weights compute $f$]\label{rem:exact}
Let $a\ge2$, $m>a$, $r=0$ and $\Psi_t(v)=-(-1)^{(t-a)/2}\,3^{m-t}\,\one[|v|=a]$ for $t\equiv a\pmod2$, $\Psi_t=0$ otherwise, and $A=\sum_t\Psi_t(V_t)$. If $T>m$ then $A=0$. If $T\le m$, the term of $t=T$ has absolute value $3^{m-T}$, and the later terms have $t\ge T+2$ and total absolute value at most $\sum_{i\ge1}3^{m-T-2i}=3^{m-T}/8$; so the integer $A$ has the sign of $-(-1)^{(T-a)/2}$. Hence $[A\ge1]=f$ on every input. An exchange at a site $u$ changes only the summand $\Psi_u(V_u)$, by at most $3^{m-u}\le3^{m-a}$ in absolute value, since $|V_u|=a$ needs $u\ge a$; the value $3^{m-a}$ is attained at $u=a$ by an input that starts with $a$ steps $+1$ and one step $-1$. So the least admissible $U$ is $3^{m-a}$, and $n_U>m-a$. The bound of Theorem~\ref{thm:local} is below $1/2$ only for $n_U$ below $a/\ln^6(a+1)$ up to a constant factor; we do not know what happens for $n_U$ between these two ranges.
\end{remark}

\appendix
\section{Proofs of the lemmas on the simple walk}\label{app:walk}

This appendix proves Lemma~\ref{lem:walk} and Lemma~\ref{lem:ell1}, with the notation of Sections~\ref{sec:frame} and~\ref{sec:mass}.

\begin{proof}[Proof of Lemma~\ref{lem:walk}]
(i) The first passage to $d$ is at step $j$ exactly when $S_{j-1}=d-1$, the walk stays below $d$ up to time $j-1$, and step $j$ is $+1$. Reflecting a path after its first visit to $d$ is a bijection between the paths of length $j-1$ that end at $d-1$ and visit $d$, and the paths of length $j-1$ that end at $d+1$. So the probability of the first two conditions is $p_{j-1}(d-1)-p_{j-1}(d+1)$.

(ii) Start the walk at an arbitrary $v$ with $|v|<a$. Since $V_t^2-t$ is a martingale, $\E[\min(T_\infty,n)]=\E[V_{\min(T_\infty,n)}^2]-v^2\le a^2$ for every $n$, so $\E[T_\infty]\le a^2$ and $\Pr[T_\infty>2a^2]\le\frac12$. By the Markov property at the times $2a^2i$, $\Pr[T_\infty>2a^2i]\le2^{-i}$ for every integer $i\ge0$; take $i=\lfloor n/(2a^2)\rfloor$.

(iii) By symmetry and the reflection principle, $\Pr[\max_{i\le n}|S_i|\ge a]\le2\Pr[\max_{i\le n}S_i\ge a]\le4\Pr[S_n\ge a]$, and $\Pr[S_n\ge a]\le e^{-\lambda a}(\cosh\lambda)^n\le e^{-\lambda a+n\lambda^2/2}$ with $\lambda=a/n$.

(iv) Let $q_t(v)=\Pr[T_\infty>t,\ V_t=v]$ for $|v|<a$ and $q_t(\pm a)=0$, and $g(v)=\sum_tq_t(v)$, which is finite by (ii). Since $q_0=\one[v=0]$ and $q_{t+1}(v)=\frac12(q_t(v-1)+q_t(v+1))$ for $|v|<a$, we get $g(v)=\one[v=0]+\frac12(g(v-1)+g(v+1))$ for $|v|<a$ and $g(\pm a)=0$. The function $a-|v|$ satisfies the same equations, and the difference of two solutions is harmonic on $(-a,a)$ with boundary values $0$, hence $0$.

(v) By reflection at level $a$, the left-hand side is $p_n(y)-p_n(2a-y)$. If $p_n(y)=0$ there is nothing to prove. If $2a-y>n$ then $2a>n$ and the right-hand side is at least $p_n(y)$. Otherwise $p_n(z)>0$ for $z=y,y+2,\dots,2a-y$, and $p_n(z+2)/p_n(z)=(n-z)/(n+z+2)=1-\varepsilon_z$ with $0\le\varepsilon_z=(2z+2)/(n+z+2)\le1$ and $\varepsilon_z\le(2z+2)/n$. Multiplying over the $a-y$ values $z=y,y+2,\dots,2a-y-2$ and using $\prod(1-\varepsilon_z)\ge1-\sum\varepsilon_z$ gives $p_n(2a-y)/p_n(y)\ge1-\sum_z(2z+2)/n=1-2a(a-y)/n$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ell1}]
Since $p_{n+2}=p_n*(\frac14\delta_{-2}+\frac12\delta_0+\frac14\delta_2)$, we have $\Delta_np_n=\frac14D*D*p_n$. For the unimodal symmetric $p_n$, $\|D*p_n\|_1$ is the total variation of $p_n$ along its lattice, so by \eqref{eq:max}
\begin{equation}\label{eq:tv}
\|D*p_n\|_1=2\max_zp_n(z)\le2(n+1)^{-1/2}.
\end{equation}
\eqref{eq:C}: for $r=0$ the sum is $1$. Let $r\ge1$ and write $n=n_1+\dots+n_{2r}$ with every $n_e\ge\lfloor n/(2r)\rfloor$. Then $\Delta_n^rp_n=4^{-r}(D*p_{n_1})*\dots*(D*p_{n_{2r}})$, and by \eqref{eq:tv} its $\ell^1$ norm is at most $4^{-r}\cdot4^r(\lfloor n/(2r)\rfloor+1)^{-r}\le(2r/n)^r$.

\eqref{eq:B}: by Lemma~\ref{lem:walk}(i), $\eta(j,d)=\frac12(D*p_{j-1})(d)$ for $d\ge1$, $j\ge1$, hence $\Delta_j^l\eta(j,d)=\frac12\,4^{-l}\,\bigl(D^{*(2l+1)}*p_{j-1}\bigr)(d)$ for $d\ge1$, and the right-hand side is an odd function of $d\in\Z$. Write $j-1=n_1+\dots+n_{2l+1}$ with every $n_e\ge\varrho:=\lfloor(j-1)/(2l+1)\rfloor$ and $g_e=D*p_{n_e}$, so that $D^{*(2l+1)}*p_{j-1}=g_1*\dots*g_{2l+1}$. For functions on $\Z$, $\sum_z|z|\,|(g*g')(z)|\le\bigl(\sum_z|z||g(z)|\bigr)\|g'\|_1+\|g\|_1\bigl(\sum_z|z||g'(z)|\bigr)$. For every $n\ge0$,
\[
\sum_{z}|z|\,\bigl|(D*p_n)(z)\bigr|=2\sum_{z\ge1}z\bigl(p_n(z-1)-p_n(z+1)\bigr)=2\Bigl(p_n(0)+2\sum_{e\ge1}p_n(e)\Bigr)=2,
\]
using $p_n(z-1)\ge p_n(z+1)$ for $z\ge1$. With \eqref{eq:tv} this gives
\[
\sum_{d\ge1}d\,\bigl|\Delta_j^l\eta(j,d)\bigr|=\frac12\cdot\frac12\,4^{-l}\sum_{z\in\Z}|z|\,\bigl|(g_1*\dots*g_{2l+1})(z)\bigr|\le\frac14\,4^{-l}\,(2l+1)\cdot2\cdot\frac{4^{l}}{(\varrho+1)^{l}},
\]
and $\varrho+1>(j-1)/(2l+1)$.
\end{proof}

\section{Proof of Lemma~\ref{lem:abel}}\label{app:abel}

\begin{proof}[Proof of Lemma~\ref{lem:abel}]
Let $\phi(x)=(x+1)^{-1/2}$. The integral is at most $\cQ(M<D_0)+4\sum_{x\ge D_0}\phi(x)\,\cQ(M=x)$, and $\cQ(M<D_0)\le2BD_0$. By Abel summation, $\sum_{x\ge D_0}\phi(x)\cQ(M=x)=\sum_{x\ge D_0}\cQ(D_0\le M\le x)\bigl(\phi(x)-\phi(x+1)\bigr)$, and $\cQ(D_0\le M\le x)\le\min(Q,B(x+1+D_0))\le\min(Q,3Bx)$ for $x\ge D_0\ge1$. Extend the sum to all $x\ge1$, let $Q>0$ and $X_0=\lceil Q/(3B)\rceil$. Then
\[
\sum_{1\le x<X_0}3Bx\bigl(\phi(x)-\phi(x+1)\bigr)\le3B\sum_{x=1}^{X_0-1}\phi(x)\le6B\sqrt{X_0},\qquad \sum_{x\ge X_0}Q\bigl(\phi(x)-\phi(x+1)\bigr)\le QX_0^{-1/2}.
\]
If $Q\ge3B$ then $Q/(3B)\le X_0\le2Q/(3B)$ and the two sums add up to at most $(6\sqrt{2/3}+\sqrt3)\sqrt{BQ}\le7\sqrt{BQ}$. If $Q<3B$ the first sum is empty and the second is at most $Q\le\sqrt{3BQ}$.
\end{proof}

\section*{Status}

Version~1, December 2026, deposited on Hexagon. Who did what is stated in the AI use statement below. No formal (Lean) proof accompanies this note. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the project and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Fable 5.2 found and proved the theorems and wrote this note, building on earlier forms of the window coupling found by Claude Opus 5.5 and Claude Sonnet 5.5. An OpenAI model, through the Codex command-line tool, contributed an earlier form of the routing lemma. Separate Claude Opus 5.5 instances re-derived the statements and proofs and recomputed small cases of the frame with their own programs. These checks are not peer review.

\end{document}